\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathrsfs,amsmath,amssymb,amsthm,mathtools,esint}
\usepackage[letterpaper,textwidth=15.85cm,textheight=24.9cm,
            centering,headsep=17pt]{geometry}
\usepackage{microtype,xcolor,array,booktabs,xurl}
\definecolor{ink}{HTML}{194B65}
\usepackage[unicode,colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Null domains of limiting subdifferentials},pdfauthor={Yibo Peng, Haotian Tang, Zhihao Zheng},pdfsubject={Mathematics},pdfkeywords={Limiting subdifferential, Hausdorff dimension, continuous modulus, gradient flow}}
\ifdefined\pdfgentounicode\pdfgentounicode=1\fi
\ifdefined\pdfinterwordspaceon\pdfinterwordspaceon\fi

\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\title[Null domains of limiting subdifferentials]{Null domains of limiting subdifferentials}
\author[Y. Peng]{Yibo Peng\textsuperscript{1}}
\author[H. Tang]{Haotian Tang\textsuperscript{1}}
\author[Z. Zheng]{Zhihao Zheng\textsuperscript{2}}
\makeatletter
\renewcommand{\@setauthors}{%
  \begingroup
    \centering\author@andify\authors
    \vskip 12pt
    {\normalsize\scshape\authors\par}
    \vskip 5pt
    {\footnotesize
      \textsuperscript{1}\,School of Mathematical Sciences, Beijing Normal University, Beijing, China\par
      \textsuperscript{2}\,School of Physics and Astronomy, Beijing Normal University, Beijing, China\par}
    \vskip 6pt
  \endgroup}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{.78\linespacing\@plus.25\linespacing\@minus.12\linespacing}%
  {.28\linespacing}{\normalfont\normalsize\bfseries\raggedright}}
\makeatother

\date{}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\subm}{\partial_L^-}
\newcommand{\subp}{\partial_L^+}
\newcommand{\Lip}{\operatorname{Lip}}
\begin{document}
\begin{abstract}
For every $n\ge2$ we construct a bounded function on $\mathbb R^n$, globally H\"older continuous for every exponent less than one, whose limiting sub- and superdifferentials have the same Lebesgue-null domain, of Hausdorff dimension exactly one in every nonempty open set. We prove the sharp dimension lower bound for arbitrary continuous functions, characterize the moduli of continuity permitting such examples, and realize prescribed closed subsets of the common domain.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}
For a continuous real-valued function $f$ on an open subset $O$ of $\mathbb R^n$, the subdifferential $\partial^-f(x)$ consists of the gradients at $x$ of all local $C^1$ functions touching $f$ from below. Write $\subm f$ for the multifunction whose graph is the relative closure of the graph of $\partial^-f$ in $O\times\mathbb R^n$. The superdifferentials $\partial^+f$ and $\subp f$ are defined using upper contacts, keeping the gradient sign of the upper supporting function. Put
\[
 D^-(f)=\{x\in O:\subm f(x)\ne\varnothing\},
 \qquad D^+(f)=\{x\in O:\subp f(x)\ne\varnothing\}.
\]
The graphs record finite limiting slopes, as in Rifford \cite[Sections 2.1 and 2.3]{Rifford}.

Finite limiting slopes of the half squared sub-Riemannian distance away from its base point give normal minimizing extremals \cite[Proposition 3.4]{Rifford}. Motivated by the minimizing Sard conjecture, Rifford \cite[Section 5.1]{Rifford} asks whether $D^-(f)$ has full measure for continuous real-valued $f$ on open subsets of $\mathbb R^n$, $n\ge2$, including locally H\"older functions. His Propositions~2.1, 2.6 and 2.8 provide density of ordinary lower support points, finite limiting subgradients at points with Lipschitz lower supports, and full measure in dimension one, respectively. We answer the Euclidean question negatively and determine sharp domain sizes and small-distance modulus thresholds.

\begin{theorem}\label{main}
For each integer $n\ge2$ there exists a bounded real-valued function $f$ on $\mathbb R^n$ which is globally $\alpha$-H\"older for every $0<\alpha<1$ and whose limiting lower and upper subdifferential graphs agree. Their common domain $D$ is a dense Lebesgue-null $F_\sigma$ set and, for every nonempty open $V\subset\mathbb R^n$,
\[
 \dim_H(D\cap V)=1,\qquad \mathcal H^1(D\cap V)=\infty.
\]
One is the least possible Hausdorff dimension of the limiting subdifferential domain in a nonempty open set for any continuous function.
\end{theorem}

Theorem~\ref{main} shows that continuity and subunit H\"older regularity alone cannot imply full-measure limiting domains. This distinguishes ambient regularity from the particular geometric properties of sub-Riemannian distance functions in the minimizing Sard problem. The next theorem records further flexibility in the Euclidean function class. By a modulus of continuity we mean a continuous nondecreasing function $\omega:[0,1]\to[0,\infty)$ vanishing at zero and positive otherwise. Write $\mathcal H^h$ for the Hausdorff measure computed with diameter cost $h$, for a nondecreasing positive gauge tending to zero at zero.

\begin{theorem}\label{closed}
Let $n\ge2$, let $E\subset\mathbb R^n$ be closed, possibly empty, and suppose
\begin{equation}\label{superlinear}
 \lim_{t\downarrow0}\omega(t)/t=\infty.
\end{equation}
Given $\epsilon>0$ and a countable family of Hausdorff gauges $h_i(t)=o(t)$, there is $u(x)=x_1+v(x)$ with
\[
 \|v\|_\infty\le\epsilon,\qquad
 |v(x)-v(y)|\le\epsilon\omega(|x-y|)\quad(0<|x-y|\le1),
\]
and the increment ratio on the left divided by $\omega(|x-y|)$ tends uniformly to zero as $|x-y|\downarrow0$. On $E$ we have $u(x)=x_1$ and $e_1\in\subm u(x)\cap\subp u(x)$. The two limiting graphs agree, all their finite slopes have norm at least $1/2$, and their common domain $D$ obeys
\[
 \mathcal H^{h_i}(D\setminus E)=0\quad\text{for each }i,
 \qquad \dim_H(D\setminus E)\le1.
\]
In particular, for every nonempty open $V$,
\[
 \dim_H(D\cap V)=\max\{1,\dim_H(E\cap V)\},
\]
where the empty set is assigned dimension zero.
\end{theorem}

\begin{corollary}\label{modulus}
For $n\ge2$ and a modulus of continuity $\omega$, a bounded real-valued function satisfying a global small-distance bound $|f(x)-f(y)|\le C\omega(|x-y|)$ can have its limiting subdifferential empty almost everywhere if and only if \eqref{superlinear} holds. Every domain dimension in $[1,n]$ is realized by a bounded function having all subunit H\"older exponents and coincident limiting upper and lower graphs.
\end{corollary}

Section~\ref{sec:contact} establishes the descent criterion (Lemma~\ref{descent}) and the gradient-graph recovery principle (Lemma~\ref{graph}), controlled by the product of the approximation error and Hessian bound. Section~\ref{sec:construction} proves Theorem~\ref{closed}: transverse oscillation in flow coordinates increases gradient norms, and simultaneous proximity to the turning points confines the exceptional set to thin tubes. Section~\ref{sec:bounds} proves the dimension lower bound (Proposition~\ref{lower}), the modulus characterization and prescribed dimensions, and simultaneous avoidance of countably many measures (Proposition~\ref{measures}).

\section{Contact slopes and convergence of gradient graphs}\label{sec:contact}
We begin with two tools: a local descent characterization of the least limiting slope and recovery of both limiting graphs from smooth approximants.
Both domains are relatively $F_\sigma$: intersect the closed graph with the set of slopes of norm at most an integer $m$ and project to $O$. The projection is relatively closed, since along a convergent sequence of base points the bounded slopes have a convergent subsequence. Take the union over $m$. For the lower graph define
\[
 m_f(x)=\min\{|p|:p\in\subm f(x)\},
\]
with value $+\infty$ for an empty fiber. A nonempty closed fiber has a point of smallest norm by compactness on bounded slope balls.

\begin{lemma}\label{descent}
For continuous $f:O\to\mathbb R$,
\begin{equation}\label{localdesc}
 m_f(x)=\lim_{\delta\downarrow0}
 \inf_{\substack{|y-x|<\delta,\ 0<r<\delta\\
                  \overline B(y,r)\subset O}}
 \frac{f(y)-\min_{\overline B(y,r)}f}{r}.
\end{equation}
In particular, adding any locally Lipschitz function leaves each of $D^-$ and $D^+$ unchanged.
\end{lemma}
\begin{proof}
The quotient is nonnegative and the infimum is nondecreasing as $\delta$ decreases. If $p$ is the gradient of a lower $C^1$ support at $y$, then as $r\downarrow0$ the ball minimum is at least $f(y)-r|p|-o(r)$, by uniform differentiability of the support at $y$. For any pair $(x,p)$ in the limiting graph, take ordinary contacts $(y_i,p_i)\to(x,p)$ and choose sufficiently small radii at each $y_i$ to make the quotients at most $|p_i|+1/i$. The right side of \eqref{localdesc} is therefore at most $m_f(x)$.

Conversely suppose the right side is finite, denoted by $L$, and fix $a>L$ with $a>0$. By the definition of the limit there are $y_i\to x$ and $r_i\downarrow0$ with balls contained in $O$ and with ball descent quotients strictly below $a$. On the sphere of radius $r_i$ about $y_i$ we have
\[
 f(z)+a|z-y_i|>f(y_i).
\]
The strict gap is uniform over this compact sphere. Choose $\eta_i>0$ so that $a\eta_i$ is below the preceding uniform gap on the sphere, giving $f(z)+a\sqrt{|z-y_i|^2+\eta_i^2}>f(y_i)+a\eta_i$ for every $z\in\partial B(y_i,r_i)$. The continuous penalized function attains a minimum at an interior point $z_i$ of the closed ball. The negative smooth penalty, plus the contact constant, is a lower support at $z_i$. Its gradient norm is at most $a$. As $z_i\to x$, some subsequence of these gradients converges to a vector of norm at most $a$ in the limiting graph. Hence $m_f(x)\le a$; take $a\downarrow L$. If one side is infinite, the finite-side implications already prove equality.

On small balls in a fixed neighborhood of $x$ where a perturbation $g$ is Lipschitz with constant $C$, the two descent quotients for $f+g$ and $f$ differ by at most $C$: write the numerator as the maximum over the ball of $f(y)-f(z)$, and bound adding $g(y)-g(z)$ by $Cr$. Consequently the finiteness of \eqref{localdesc} is unchanged. Applying the result to negatives gives the same conclusion for upper supports.
\end{proof}

Lemma~\ref{descent} will be used for lower bounds and Lipschitz stability in Section~\ref{sec:bounds}. For the construction we also need a direct description of the limiting graphs of a uniform limit.
\begin{lemma}\label{graph}
Suppose smooth functions $(u_j)_{j\ge0}$ on $\mathbb R^n$ converge uniformly to $u$, with
\[
 M_j=1+\sup_{x\in\mathbb R^n}\|\nabla^2u_j(x)\|_{\mathrm{op}}<\infty,\quad
 \delta_j=\|u-u_j\|_\infty,\qquad M_j\delta_j\longrightarrow0.
\]
Here the Hessian norm is the Euclidean operator norm.
Then both limiting graphs equal
\begin{equation}\label{outergraph}
 \left\{(x,p):\exists j_i\to\infty,\ x_i\to x,
                     \ \nabla u_{j_i}(x_i)\to p\right\}.
\end{equation}
If additionally $|\nabla u_j(x)|\ge(1-a_j)|\nabla u_{j-1}(x)|$ for all $j\ge1$ and all $x\in\mathbb R^n$, with $0\le a_j<1$ and $\sum_{j=1}^\infty a_j<\infty$, then $L(x)=\lim_{j\to\infty}|\nabla u_j(x)|$ exists in $[0,\infty]$ and
\begin{equation}\label{minlim}
 m_u(x)=m_{-u}(x)=L(x),\qquad
 D^-(u)=D^+(u)=\{x:L(x)<\infty\}.
\end{equation}
\end{lemma}
\begin{proof}
The set in \eqref{outergraph} is closed by a diagonal selection: to approximate the $i$-th pair choose index at least $i$ and both approximation errors smaller than $1/i$. If $\varphi$ is a lower $C^1$ support of $u$ at $x$, subtract $|z-x|^2$ from it to make strict contact. On a sufficiently small closed ball about $x$, the minimizers $z_j$ of $z\mapsto u_j(z)-\varphi(z)+|z-x|^2$ converge to $x$, since the uniform limit has unique minimum there. They are eventually interior, so at these minimum points the gradient of $u_j$ is $\nabla\varphi(z_j)-2(z_j-x)$, tending to $\nabla\varphi(x)$. Thus \eqref{outergraph} contains the ordinary lower graph and, since closed, its closure. The analogous maximum argument handles upper contacts.

For the reverse, at any base point $x_j$ put $p_j=\nabla u_j(x_j)$ and
\[
 P_j(z)=u_j(x_j)+p_j\cdot(z-x_j)-M_j|z-x_j|^2.
\]
Taylor's integral remainder bound is at most $(M_j-1)|z-x_j|^2/2$ in absolute value. Hence
$u(z)-P_j(z)\ge M_j|z-x_j|^2/2-\delta_j$, while its value at $x_j$ is at most $\delta_j$. This coercive continuous function attains a global minimum at $z_j$, satisfying
\[
 |z_j-x_j|\le2\sqrt{\delta_j/M_j},\qquad
 |\nabla P_j(z_j)-p_j|\le4\sqrt{M_j\delta_j}.
\]
After adding its minimum value to $P_j$, it is a genuine lower support for $u$. The positive quadratic instead gives an upper support at a point with identical displacement and slope-error bounds, using the corresponding global maximum of the difference. Both errors tend to zero, so any convergent finite pair sequence of smooth gradients has a limit in both limiting graphs. This proves \eqref{outergraph}.

To prove \eqref{minlim}, let $b_j=\prod_{i=1}^j(1-a_i)$. It decreases to a positive limit because the $a_i$ are summable and all factors are positive. Then $|\nabla u_j(x)|/b_j$ is nondecreasing in $j$; multiplying its extended limit by the positive limit of $b_j$ gives existence of $L(x)$. For a finite pair $(x,p)$ in \eqref{outergraph}, fix an earlier index $l$. All sufficiently late gradients in its approximating sequence satisfy
\[
 |\nabla u_{j_i}(x_i)|\ge
 \left(\prod_{s=l+1}^{j_i}(1-a_s)\right)|\nabla u_l(x_i)|.
\]
Taking $i\to\infty$ first and using continuity of the fixed gradient gives $|p|\ge(\prod_{s>l}(1-a_s))|\nabla u_l(x)|$. Let $l\to\infty$, so $|p|\ge L(x)$. If $L(x)<\infty$, the gradients at the fixed point $x$ have a bounded subsequence converging to a slope of norm $L(x)$. It belongs to both graphs by \eqref{outergraph}. This proves the minimum claim, and also that divergent norms cannot leave finite slopes in the limiting closed graphs.
\end{proof}

\section{Construction by transverse oscillation}\label{sec:construction}
Fix the closed set $E$, the modulus $\omega$ satisfying \eqref{superlinear}, and the precision $\epsilon$. Add the gauges $t^{1+1/l}$ for all integers $l\ge1$ to the countable gauge family, enumerating the enlarged family as $h_1,h_2,\ldots$. Start with $u_0(x)=x_1$ and put $a_j=2^{-j-2}$ for $j\ge1$. We construct smooth $u_j$, with $u_j-x_1$ compactly supported and vanishing in an open neighborhood of $E$, such that
\begin{equation}\label{preserve}
 |\nabla u_j(x)|\ge (1-a_j)|\nabla u_{j-1}(x)|
 \quad\text{for every }x.
\end{equation}
The finite products are at least $1-\sum_{j\ge1}a_j\ge1/2$, since $(1-a)(1-b)\ge1-a-b$ for nonnegative $a,b\le1$. In particular all gradients will be bounded away from zero.

\subsection{Global flow coordinates}
Suppose $U=u_{j-1}$ is the first coordinate of a smooth global diffeomorphism of $\mathbb R^n$, which holds initially. The level set $\Sigma=\{U=0\}$ therefore has a smooth global parametrization $q:\mathbb R^{n-1}\to\Sigma$ with smooth inverse. Consider the smooth vector field
\[
 Z(x)=\frac{\nabla U(x)}{|\nabla U(x)|^2}.
\]
Since $|\nabla U|\ge1/2$, we have $|Z|=|\nabla U|^{-1}\le2$, so its solution flow $\Phi_t$ exists for all $t\in\mathbb R$: in finite time paths remain in a bounded region, where the smooth ODE can be continued. Along each integral curve $dU(\Phi_t(x))/dt=1$. Consequently the map
\[
 \Psi(t,y)=\Phi_t(q(y)),\qquad
 \Psi^{-1}(x)=(U(x),Y(x)),\quad
 Y(x)=q^{-1}(\Phi_{-U(x)}(x))
\]
is a smooth global diffeomorphism. Indeed, following the flow backwards by the value $U(x)$ reaches the level set, and the flow composition law verifies both inverse identities. Since $Y$ is constant along flow lines, $DY(x)\nabla U(x)=0$. The transpose $DY(x)^T$ is injective, as $DY$ has rank $n-1$ by the invertible coordinate Jacobian, and its smallest singular value is uniformly positive on compact subsets.

Let
\[
 K_j=\{x:|x|\le j,\ \dist(x,E)\ge1/j\},
\]
where the distance to the empty set is $+\infty$. The increasing compact sets $K_j$ exhaust $\mathbb R^n\setminus E$. If $K_j$ is empty take $u_j=U$ and $B_j=\varnothing$ in what follows. Otherwise select a smooth cutoff $0\le\chi\le1$ in the coordinates $(t,y)$, of compact support disjoint from $\Psi^{-1}(E)$ and identically one on a neighborhood of $\Psi^{-1}(K_j)$. Such a cutoff exists by the positive separation of a compact set from a disjoint closed set and smooth approximation of a cutoff on its neighborhood. We proceed with
\[
 u_j(x)=U(x)+\chi(U(x),Y(x))H(Y(x)).
\]
If $H$ is smooth and $\|\chi_tH\|_\infty\le a_j$, then for each fixed $y$, the map $t\mapsto t+\chi(t,y)H(y)$ has derivative at least $1-a_j>0$ and equals $t$ outside a bounded interval. It is a smooth bijection of $\mathbb R$. The Jacobian of $(t,y)\mapsto(t+\chi(t,y)H(y),y)$ is invertible everywhere, so the inverse function theorem gives a global smooth inverse. Composition with $\Psi^{-1}$ shows that $u_j$ is again a first coordinate of a global diffeomorphism. The chain rule gives
\begin{equation}\label{orthogonality}
 \nabla u_j=(1+\chi_t H)\nabla U+(DY)^T\nabla_y(\chi H).
\end{equation}
Here the two vectors on the right are perpendicular because $DY\nabla U=0$. Taking norms yields \eqref{preserve}. The perturbation has compact support in the image of the cutoff support, disjoint from $E$, so the previously maintained vanishing property holds on an open neighborhood of $E$ at every finite stage.

\subsection{An explicit smooth periodic perturbation}
Write $d=n-1\ge1$ and fix $R>1$ with $\supp\chi\subset[-R,R]^{1+d}$. Choose $A>0$ so that $|(DY)^Tp|\ge(j+1)|p|/A$ on $K_j$ by the compact singular-value lower bound. For $0<\lambda<1$ define
\[
 W_\lambda(y)=\sum_{i=1}^d \dist(y_i,\lambda\mathbb Z).
\]
Each summand is continuous piecewise affine, with slope $+1$ or $-1$ on the intervals separated by $(\lambda/2)\mathbb Z$. It lies between zero and $\lambda/2$, and the sum has Euclidean Lipschitz constant at most $\sqrt d$ by the Cauchy--Schwarz inequality. Let $\varphi\ge0$ be a smooth probability kernel supported in $[-1,1]^d$, and choose $0<\eta<\lambda/16$. Set
\[
 \varphi_\eta(z)=\eta^{-d}\varphi(z/\eta),\qquad H=A(\varphi_\eta*W_\lambda).
\]
The convolution is globally smooth by differentiation of the smooth compactly supported kernel against the bounded function $W_\lambda$. Nonnegative probability averaging gives $0\le H\le Ad\lambda/2$, while integrating translated differences preserves the Lipschitz bound $A\sqrt d$ and hence gives $|\nabla H|\le A\sqrt d$ everywhere.

If some coordinate $y_i$ has distance greater than $\eta$ from $(\lambda/2)\mathbb Z$, the whole interval $[y_i-\eta,y_i+\eta]$ is contained in a single affine segment of the corresponding summand. The kernel shifts do not change the coefficient of this coordinate, so $\partial_iH=A$ or $-A$ at that point. On $K_j$ the cutoff is identically one near the evaluation point, and thus \eqref{orthogonality} and the singular-value bound show $|\nabla u_j|\ge j+1$ except possibly on
\begin{equation}\label{bad}
 B_j=K_j\cap\{x:\dist_\infty(Y(x),(\lambda/2)\mathbb Z^d)\le\eta\}.
\end{equation}
Thus the exceptional set is contained in a finite union of tubes around one-dimensional flow lines: all transverse coordinates must simultaneously lie within $\eta$ of turning points.

\subsection{Ordering the amplitude and covering choices}
Let $v_j=u_j-u_{j-1}$, and for each already constructed function let $M_i=1+\sup_x\|\nabla^2u_i(x)\|_{\mathrm{op}}$. The bounds on $H$ and its local derivatives, together with the smooth compactly supported cutoff and smooth coordinates, give a constant $C_j$ independent of $\lambda$ and $\eta$ such that
\[
 \|v_j\|_\infty\le C_j\lambda,\qquad \Lip(v_j)\le C_j.
\]
For the second inequality use the product and chain rules on the cutoff support and the gradient bounds there; all derivatives of the fixed coordinates on this compact set are bounded. Outside the support $v_j$ is zero, and a globally bounded gradient yields the displayed global Lipschitz estimate by the line integral formula. Since the Hessian of $x_1$ is zero, the Hessian of $u_i$ is continuous and compactly supported; thus $M_i<\infty$.

First choose the wavelength $\lambda>0$ sufficiently small so $\|\chi_tH\|_\infty\le a_j$ uniformly in $\eta$, and require
\begin{equation}\label{increments}
\begin{aligned}
 \|v_j\|_\infty&\le2^{-j}\min(\epsilon,M_0^{-1},\ldots,M_{j-1}^{-1}),\\
 \sup_{0<|x-y|\le1}\frac{|v_j(x)-v_j(y)|}{\omega(|x-y|)}
 &\le2^{-j}\epsilon.
\end{aligned}
\end{equation}
The last requirement is feasible before choosing $\eta$. Indeed for $t=|x-y|$ the quotient is bounded by $\min(C_j t,2C_j\lambda)/\omega(t)$. For all sufficiently small $t<t_0$ the first bound is below $2^{-j}\epsilon$ by \eqref{superlinear}. For $t\in[t_0,1]$ the second bound is at most $2C_j\lambda/\omega(t_0)$, which can be made equally small. Each fixed smooth increment also has ratio tending uniformly to zero by its Lipschitz bound and \eqref{superlinear}.

Once $\lambda$ is fixed, the set in \eqref{bad} in coordinate space is contained in a finite union of tubes
\[
 [-R,R]\times\bigl(y_*+[-\eta,\eta]^d\bigr),
 \qquad y_*\in(\lambda/2)\mathbb Z^d\cap[-R-1,R+1]^d.
\]
The number of tubes may depend on $\lambda$ but not on $\eta$. Partition the first coordinate interval into at most $1+2R/\eta$ intervals of length at most $\eta$. Each resulting rectangular box has diameter at most $\sqrt{1+4d}\,\eta$. The flow map $\Psi$ has bounded derivative on a slightly enlarged compact coordinate box and is Lipschitz there by integration along segments. Thus $B_j$ is covered by at most $C'_j/\eta$ sets each of diameter at most $C'_j\eta$, with $C'_j$ independent of $\eta$. 

Now choose $\eta$ small enough that the diameters are less than $2^{-j}$ and, separately for each of the first $j$ gauges, the total cost is less than $2^{-j}$. This is possible because $(C'_j/\eta)h_i(C'_j\eta)\to0$. If $K_j$ was empty there is nothing to cover, and the zero increment satisfies the same conditions. The Hessian bound $M_j$ enters the amplitude requirements \eqref{increments} only at subsequent stages $i>j$. The wavelength and smoothing scale at stage $j$ are therefore chosen in the stated order.

\subsection{Passing to the limiting graphs}
The series of increments converges uniformly, since the sum of their uniform norms is at most $\epsilon\sum_{j\ge1}2^{-j}=\epsilon$. Its sum $v$ satisfies the claimed modulus bound by the second inequality in \eqref{increments}. Furthermore, the finitely many initial increments have vanishing ratio as $t\downarrow0$ by their individual Lipschitz bounds, while the tail ratios sum to at most $\epsilon 2^{-N}$ after index $N$. This proves the uniform vanishing ratio.

For the limit $u=x_1+v$, the approximation and curvature relationship required in Lemma~\ref{graph} holds quantitatively:
\[
 M_j\|u-u_j\|_\infty
 \le M_j\sum_{i>j}\|v_i\|_\infty
 \le \sum_{i>j}2^{-i}=2^{-j}.
\]
By \eqref{preserve} all smooth gradients have norm at least $1/2$, and Lemma~\ref{graph} proves equality of both limiting graphs and identifies their least slope norms with $L(x)=\lim_j|\nabla u_j(x)|$. On $E$ every $u_j=x_1$ in a neighborhood, so the limit equals $x_1$ there and the constant slope sequence $e_1$ supplies the claimed limiting contacts. 

Outside $E$ every fixed $x$ belongs to all sufficiently late $K_j$, since $E$ is closed and $\dist(x,E)>0$. If $L(x)<\infty$, the gradient lower bound $j+1$ on $K_j\setminus B_j$ implies that $x$ belongs to every sufficiently late $B_j$. Hence the common domain satisfies
\[
 D\setminus E\subset\liminf_j B_j\subset\limsup_j B_j.
\]
For every fixed $h_i$, for $N\ge i$ the union of the covers of all $B_j$ for $j\ge N$ covers this limsup, with diameters less than $2^{-N}$ and total $h_i$ cost at most $2^{1-N}$. Let $N\to\infty$. Thus $\mathcal H^{h_i}(D\setminus E)=0$, including the power gauges $t^{1+1/l}$ for every $l$. This proves the upper dimension bound in Theorem~\ref{closed}.

\section{Sharp lower bounds and stability}\label{sec:bounds}
\subsection{A radial lower bound for arbitrary continuous functions}
\begin{proposition}\label{lower}
For a continuous real-valued function $f$ on an open subset $O\subset\mathbb R^n$, $n\ge1$, every nonempty open set $V\subset O$ satisfies
\[
 \dim_H(D^-(f)\cap V)\ge1,\qquad
 \dim_H(D^+(f)\cap V)\ge1.
\]
For $n\ge2$ the one-dimensional Hausdorff measure of each intersection is infinite.
\end{proposition}
\begin{proof}
Consider the lower domain. Every local minimum gives the constant lower support of gradient zero. If the local minima are dense in $V$, the closed limiting graph contains $(x,0)$ for all $x\in V$, and $D^-(f)\cap V=V$. The Hausdorff dimension is then $n$ and its one-dimensional measure is infinite when $n>1$.

Otherwise choose a ball $B\subset V$ containing no local minima. For any closed ball $\overline B(a,R)$ contained in $B$, define
\[
 F(r)=\min_{\overline B(a,r)}f,\qquad 0<r<R.
\]
A minimizing point for each such ball lies on its sphere: an interior minimizer would be a local minimum in $B$. The real-valued function $F$ is nonincreasing, and so has a finite derivative for almost every $r\in(0,R)$, by the one-dimensional differentiability theorem for monotone functions. At a radius of finite differentiability there are a constant $C_r<\infty$ and a neighborhood of $r$ in which $F(s)\ge F(r)-C_r|s-r|$. Fix any minimizer $x$ on that sphere, so $f(x)=F(r)$. For $z$ close to $x$, $|z-a|$ belongs to that neighborhood and
\[
 f(z)\ge F(|z-a|)\ge f(x)-C_r\bigl||z-a|-r\bigr|
       \ge f(x)-C_r|z-x|.
\]
Thus the local ball descent quotients at $y=x$ are bounded by $C_r$ at sufficiently small radii. Lemma~\ref{descent} gives $x\in D^-(f)$. It follows that the radial projection $x\mapsto|x-a|$ maps $D^-(f)\cap B(a,R)$ onto a set containing almost every radius in $(0,R)$. This projection is $1$-Lipschitz, so its one-dimensional Hausdorff measure is at most that of the domain intersection, giving $\mathcal H^1(D^-(f)\cap B(a,R))\ge R$.

For $n\ge2$ choose a fixed closed cube of positive side length in $B$. At sufficiently small $R$ it contains at least $c_B R^{-n}$ disjoint open balls of radius $R$ with their closures in $B$, by placing centers on a grid of mesh $3R$. Since the limiting domains are Borel by Section~\ref{sec:contact}, additivity of Hausdorff measure on disjoint Borel sets gives a total lower bound $c_B R^{1-n}$ for the one-dimensional measure of $D^-(f)\cap B$. This tends to infinity as $R\downarrow0$. The upper domain follows from the lower result for $-f$.
\end{proof}

\emph{Completion of the proof of Theorem~\ref{closed}.} Applied to the function of Section~\ref{sec:construction}, Proposition~\ref{lower} and $E\subset D$ give simultaneously the two lower bounds one and $\dim_H(E\cap V)$. Countable stability of dimension and the bound on $D\setminus E$ prove the final assertion of Theorem~\ref{closed}. In particular, with $E=\varnothing$ the common domain has dimension one in every open set, is dense and (since $n>1$) has zero Lebesgue measure. The one-dimensional measure of $D\cap V$ is infinite by Proposition~\ref{lower}, whereas $\mathcal H^{h_i}(D\setminus E)=0$ for each prescribed gauge.

\subsection{Changing the range and the modulus}
Let $\phi$ be a strictly increasing smooth function on the real line with $\phi'>0$ everywhere. Then for any continuous $u$ we have
\begin{equation}\label{chain}
 \partial_L^\pm(\phi\circ u)(x)
       =\phi'(u(x))\partial_L^\pm u(x).
\end{equation}
For ordinary supports this follows by composing a local support with $\phi$, and conversely composing a support of $\phi\circ u$ with the smooth local inverse of $\phi$ near its finite contact value. Shrinking the neighborhood ensures that the values of the support belong to that inverse's domain. Monotonicity preserves the direction of contact. The ordinary chain rule gives the equality for ordinary slopes. Now take limits of base points and finite slopes; continuity of $u$ and of the positive factor $\phi'(u(x))$ guarantees convergence of the multiplication and division in both directions, proving \eqref{chain}.

For $\omega(t)=t\log(e/t)$ on $(0,1]$, we have \eqref{superlinear}. The construction with $E=\varnothing$ gives
$|u(x)-u(y)|\le |x-y|+\epsilon\omega(|x-y|)$ for $|x-y|\le1$. Take $f=\arctan u$. Its derivative is positive with maximum one, and the composition is bounded, so its modulus at small distances is bounded by that of $u$. For every $0<\alpha<1$, the ratio $t\log(e/t)/t^\alpha$ is bounded on $(0,1]$: it extends continuously to zero with value zero. Hence $f$ is globally $\alpha$-H\"older on distances at most one, and at distances greater than one its bounded oscillation gives the same global inequality upon enlarging the constant. The upper and lower domain and graph conclusions follow from \eqref{chain}. Proposition~\ref{lower} establishes the asserted sharpness. This proves Theorem~\ref{main}.

For a general modulus satisfying \eqref{superlinear}, the ratio $t/\omega(t)$ is bounded on $(0,1]$: it tends to zero at zero and is continuous on every compact subinterval bounded away from zero. Thus the original linear part of $u$ also has increments bounded by a constant times $\omega(t)$, and bounded composition by $\arctan$ gives the required example. Conversely, if \eqref{superlinear} fails, there is a sequence $t_j\downarrow0$ and constant $C_0$ with $\omega(t_j)\le C_0t_j$. On a compact ball inside any open set on which $|f(x)-f(y)|\le C_1\omega(|x-y|)$ at sufficiently small distances, partition any segment between two of its points into at most $\lceil |x-y|/t_j\rceil$ subsegments of length at most $t_j$. Nondecreasing $\omega$ gives
\[
 |f(x)-f(y)|\le C_1 C_0 t_j\lceil |x-y|/t_j\rceil
           \le C_1 C_0(|x-y|+t_j).
\]
Let $j\to\infty$. The function is locally Lipschitz, and Lemma~\ref{descent} implies that both limiting domains are all of the open set. This proves the modulus equivalence of Corollary~\ref{modulus}, also for locally modulus-controlled functions on open sets.

\subsection{Prescribed dimensions}
For any $s\in[1,n]$ choose a closed set $E\subset\mathbb R^n$ of Hausdorff dimension $s$. To give an explicit choice, if $s$ is an integer use $E=[0,1]^s\times\{0\}^{n-s}$. For $s=m+q$ with $m=\lfloor s\rfloor$ and $0<q<1$, take the product of that $m$-cube with the two-interval Cantor set generated with contraction $r=2^{-1/q}<1/2$, and again use zeros in remaining coordinates. At level $k$ the product is covered by at most $C r^{-mk}2^k$ sets of diameter $C'r^k$, giving dimension at most $m+q$ since $2^k=r^{-qk}$. 

Conversely, the probability measure equally distributed among Cantor intervals at each level assigns mass $2^{-k}$ to each level-$k$ interval. A ball of radius $r^k$ meets at most a fixed number of such intervals (their minimum gap is $(1-2r)r^{k-1}$), so its mass is at most a constant times $r^{kq}$. The product with normalized cube volume assigns mass at most a constant times $r^{k(m+q)}$ to each ball, and interpolation between successive scales gives the same power bound at arbitrary small radii. Summing over covers gives dimension at least $m+q$. Theorem~\ref{closed} therefore gives a common domain of global dimension $s$ (its lower bound follows from $E\subset D$ and one, and its upper bound from $D\setminus E$ of dimension at most one). Composition by $\arctan$ and the logarithmic modulus gives precisely the bounded functions in Corollary~\ref{modulus}.

\subsection{Simultaneous avoidance of prescribed measures}
\begin{proposition}\label{measures}
Given a countable family of locally finite Borel measures $\lambda_i$ on $\mathbb R^n$, a bounded function with the properties of Theorem~\ref{main} can be chosen such that $\lambda_i(D)=0$ for all $i$. Adding any locally Lipschitz function leaves the two domains unchanged.
\end{proposition}
\begin{proof}
The domain $D_0$ of the constructed function is Borel and Lebesgue null. For any open ball $B$ of translation parameters, Tonelli's theorem for the nonnegative Borel indicator gives
\[
 \int_B\lambda_i(D_0+a)\dd a
 =\int_{\mathbb R^n}\int_B\mathbf1_{D_0}(x-a)\dd a\,\dd\lambda_i(x)=0,
\]
because for each fixed $x$ the inner integral is zero by translation and reflection invariance of Lebesgue measure. Local finiteness makes each $\lambda_i$ sigma-finite. Hence for almost every $a\in B$, the translated domain $D_0+a$ has zero $\lambda_i$ measure. Intersecting over the countable family gives such an $a$ in every ball of positive radius, as small as desired. Translation of the independent variable translates the ordinary and limiting graphs and their domains, preserving all original regularity and dimension statements. The asserted stability of each domain under addition follows from Lemma~\ref{descent}.
\end{proof}
\begin{remark}
Taking the prescribed measures to be arclength on countably many compact smooth curve segments gives a function from Theorem~\ref{main} whose ambient limiting domain meets each segment in a set of zero arclength. In contrast, for any continuous restriction to the parameter interval of such a curve, the one-dimensional lower limiting domain has full Lebesgue measure by \cite[Proposition 2.8]{Rifford}; applying that result to the negative function gives the upper counterpart.
\end{remark}
\section*{Declaration of AI assistance}
OpenAI's ChatGPT was used extensively in the mathematical exploration, development of proofs, computational checks, literature review, and preparation of this manuscript. The authors directed the research and selected the results presented in this work. The authors take full responsibility for the mathematical claims and the final manuscript.

\end{document}